\documentclass[11pt]{article}
\usepackage[letterpaper,margin=1in]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,booktabs,array,microtype,xcolor,tikz}
\usetikzlibrary{arrows.meta,positioning,fit,backgrounds}
\definecolor{ink}{HTML}{1A1A1A}
\definecolor{accent}{HTML}{1E4E79}
\definecolor{warm}{HTML}{9E3A26}
\definecolor{softblue}{HTML}{EBF2F7}
\definecolor{softwarm}{HTML}{F9ECE9}
\definecolor{softgray}{HTML}{F4F5F7}
\usepackage[colorlinks=true,linkcolor=blue!55!black,citecolor=accent!80!black,urlcolor=blue!55!black]{hyperref}
\input{glyphtounicode}
\pdftrailerid{}
\hypersetup{
  pdftitle={Compressing Pebbling Demand Curves on Series-Parallel Networks},
  pdfauthor={Sulaiman Appozai},
  pdfsubject={Graph pebbling}
}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\pos}[1]{\bigl(#1\bigr)_{+}}
\newcommand{\cart}{\mathbin{\square}}
\newcommand{\verification}[1]{\section*{Verification and disclosure}\begingroup\small #1 AI tools assisted with proof development, formalization, drafting, and checks. This preprint has not undergone external peer review.\par\endgroup}

\title{\bfseries Compressing Pebbling Demand Curves on\\Series--Parallel Networks}
\author{Sulaiman Appozai\thanks{Email: \href{mailto:appozai@proton.me}{\texttt{appozai@proton.me}}}}
\date{December 2026}

\begin{document}
\maketitle

\begin{abstract}
Let $N$ be a valid directed two-terminal series--parallel network in which every physical arc~$e$ points forward and has integer firing cost $a_e\ge 2$ producing one arrival per firing, with arbitrary fixed nonnegative internal pebble stocks~$C$ and both terminal stocks excluded. Write $F_N(q)$ for the minimum source supply required to deliver $q\ge 0$ new arrivals to the sink under \emph{arbitrary} legal interleavings of moves along the arcs of~$N$. We first prove both attainability and necessity of the exact composition law
\[
  F_e(q)=a_e q,\qquad
  F_{A\parallel B}(q)=\min_{0\le i\le q}\bigl(F_A(i)+F_B(q-i)\bigr),\qquad
  F_{A\circ B}(q)=F_A\bigl(\pos{F_B(q)-C(m)}\bigr),
\]
where $m$ is the unique join vertex owned by the series composition $A\circ B$.

Our main theorem establishes that $F_N$ is discrete convex and admits a sharp finite compression \emph{independent of all stock magnitudes}. Specifically, the entire infinite marginal sequence $\Delta F_N(q)=F_N(q)-F_N(q-1)$ ($q\ge 1$) has the canonical form
\[
  0^z,\; b_1,\dots,b_E,\; \lambda,\lambda,\dots,
  \qquad 0<b_1\le\cdots\le b_E<\lambda,
\]
where $\lambda$ is the minimum product of arc costs along any directed source-to-sink path in~$N$, the free run satisfies $z\le \sum_v C(v)$ (over interior vertices), and the number of intermediate marginals (counted with multiplicity) satisfies $E\le s$, where $s$ is the number of series joins in the decomposition. The bound is exact: $k\ge 1$ parallel two-edge paths with $a_e=2$ and unit midpoint stock attain $E=k=s$, and a three-edge path with unit stock at its first interior vertex has marginals $6,8,8,\dots$, showing that intermediate marginals need not be powers of two. Using monotone cursors and direct multiplication/division on the tails, parallel merge and series composition evaluate directly on the compressed tuples $(z,[b_1,\dots,b_E],\lambda)$ in linear time in the child descriptions, yielding $O(m^2)$ node-level arithmetic operations and stored entries across an $m$-node decomposition (improving on the $O(|N|M)$ mass-capped truncated profile bound for large stocks), together with polynomial bit lengths controlled by $F_N(q)\le q\lambda$ and $\lambda\le \prod_e a_e$. We also prove sharp pointwise stock-interval bounds $F_U\le F_C\le F_L$ for $L\le C\le U$, exact budget-query inversion, and exact mass-capped prefix truncation using an absent suffix. Finally, we prove that an embedded ordinary-cost network (two pebbles per move) supplies a sufficient strategy in any ambient simple graph while exhibiting a concrete $K_3$ separation showing that failure on chosen directed arcs gives no ordinary lower bound. All core theorems are formalized end-to-end in a standalone Lean~4.37.1 and Mathlib~v4.37.1 package (\texttt{PaperD3Audit}, zero \texttt{sorry}, zero custom axioms, zero \texttt{native\_decide}) and cross-checked by an independent Python verifier.
\end{abstract}

\section{Introduction and relation to prior work}\label{sec:intro}

In graph pebbling~\cite{chung1989,moews1992,hurlbert1999,bccmw2005}, moving a pebble across a directed arc~$e=(u,v)$ of firing cost $a_e\ge 2$ consumes $a_e$ pebbles at~$u$ and places one pebble at~$v$ (ordinary pebbling takes $a_e=2$). When computing minimum source supplies on structured two-terminal subnetworks~\cite{valdes1982} with arbitrary fixed internal helper piles~$C$, a naive demand table stores $F_N(q)$ for every $q$ up to a mass budget~$M$, incurring work and storage proportional to~$M$ even when the internal stocks are written in binary and may be astronomically large.

This paper proves that on any directed two-terminal series--parallel network~$N$, the entire \emph{infinite} demand curve $F_N\colon\mathbb{Z}_{\ge 0}\to\mathbb{Z}_{\ge 0}$ is discrete convex and collapses to a canonical triple $(z,[b_1,\dots,b_E],\lambda)$ recording its free run~$z$, its sorted intermediate marginals $0<b_1\le\cdots\le b_E<\lambda$, and its constant tail slope~$\lambda$, with $E\le s$ bounded solely by the number of series joins~$s$ and completely independent of the stock vector~$C$.

\paragraph{Comparison with companion papers.}
Our results complement three companion preprints without overlap:
\begin{itemize}\setlength{\itemsep}{2pt}
  \item \textbf{Paper~Y~\cite{paperY}} characterizes unrestricted pebbling via edge-flow deficits and derives closed-form path formulas and two-inequality uniform multi-output fan criteria. Those path and fan formulas appear here only as concrete special cases (such as the three-edge path in Proposition~\ref{prop:nonpow2}).
  \item \textbf{Paper~T3~\cite{paperT3}} determines exact capacities of \emph{selected feeder--fan--downstream architectures} consisting of a feeder tree, a single fan vertex, and a downstream tree with nested targets. Here the routing topology is an arbitrary directed two-terminal series--parallel decomposition with general arc costs $a_e\ge 2$, and the central theorem compresses the \emph{entire infinite demand curve} to size at most $s+2$.
  \item \textbf{Paper~D2~\cite{paperD2}} proves exact multi-target minimal-demand packing and exact equivalence for arbitrary prescribed coordinate words $W\in\{H,V\}^*$ on Cartesian products $G\cart H$. Here the restriction is to a fixed directed two-terminal SP arc set rather than a stage-word sequence on a product graph.
\end{itemize}

\paragraph{Scope guardrail.}
Every lower bound in this paper holds strictly inside the prescribed directed two-terminal SP network~$N$. When $N$ (with $a_e=2$) is embedded in a larger undirected simple graph~$G$, any delivery witness on~$N$ lifts to a valid ordinary pebbling witness in~$G$ (Proposition~\ref{prop:ambient}(a)). However, failure on the chosen directed arcs of~$N$ does \emph{not} certify ordinary pebbling failure in~$G$ (Proposition~\ref{prop:ambient}(b) gives an explicit $K_3$ separation).

\begin{table}[tp]
\centering
\footnotesize
\begin{tabular}{@{}>{\raggedright\arraybackslash}p{0.27\textwidth}>{\raggedright\arraybackslash}p{0.28\textwidth}>{\raggedright\arraybackslash}p{0.39\textwidth}@{}}
\toprule
Result & Main statement & Lean module and key declarations \\
\midrule
Path cost product (Prop.~\ref{prop:minpath}) & $\lambda(N)=\min$ path cost product; $2\le\lambda\le\prod_e a_e$ & \texttt{Network}: \texttt{exists\_minPath}, \texttt{minPathCost\_le\_of\_path} \\
Exact composition (Thm.~\ref{thm:comp}) & Arbitrary interleavings $\iff F_N(q)\le p$ & \texttt{Network}: \texttt{parallel\_trace\_split}, \texttt{series\_trace\_split}, \texttt{delivers\_iff\_demand\_le} \\
Parallel merge (Lem.~\ref{lem:merge}) & Greedy cursor merge attains min-plus convolution & \texttt{Compression}: \texttt{sum\_mergeSeq\_eq\_inf}, \texttt{eval\_mergeCurve\_exact} \\
Disjoint-block bound (Lem.~\ref{lem:block}) & At most $E_A+E_B+1$ intermediate series blocks & \texttt{Compression}: \texttt{series\_intermediate\_count\_le} \\
Sharp compression (Thm.~\ref{thm:compress}) & Convex; $0^z,b_1,\dots,b_E,\lambda^\infty$; $E\le s$; $z\le\sum C$ & \texttt{Compression}: \texttt{compressNet\_evalFast}, \texttt{compressNet\_mid\_length\_le\_seriesCount}, \texttt{demand\_convex} \\
Sharpness \& examples (Thm.~\ref{thm:sharp}, Prop.~\ref{prop:nonpow2}) & $k$ parallel 2-paths attain $E=k=s$; $(6,8,8,\dots)$ & \texttt{Bounds}: \texttt{sharpFamily\_mid\_length\_eq\_seriesCount}, \texttt{threeEdgePath\_compress} \\
Stock intervals \& cap (Thm.~\ref{thm:intervals}, Prop.~\ref{prop:cap}) & $F_U\le F_C\le F_L$; absent-suffix truncation & \texttt{Bounds}: \texttt{demand\_interval\_bounds}, \texttt{truncProfile\_getElem?\_eq\_capEval} \\
Complexity \& inversion (Thm.~\ref{thm:complexity}, Prop.~\ref{prop:invert}) & $\le 4m^2$ node-work model; exact budget query & \texttt{Bounds}: \texttt{totalMidStored\_le}, \texttt{totalNodeWork\_le\_four\_mul\_sq}, \texttt{maxDeliverable\_spec} \\
Ambient guardrail (Prop.~\ref{prop:ambient}) & Sufficiency lift; $K_3$ directed-vs-ordinary gap & \texttt{Bounds}: \texttt{embedded\_sp\_steps\_lift}, \texttt{k3\_ambient\_separation} \\
\bottomrule
\end{tabular}
\caption{Summary of results in Paper~D3 and their exact Lean~4.37.1 declarations (\texttt{PaperD3Audit}, three source modules: \texttt{Network}, \texttt{Compression}, and \texttt{Bounds}).}
\label{tab:overview}
\end{table}

\section{Directed series--parallel networks and operational semantics}\label{sec:network}

A \emph{physical directed arc} is a quadruple $e=(\mathrm{id},u,v,a)$ consisting of a unique identifier $\mathrm{id}\in\mathbb{Z}_{\ge 0}$, a source $u\in V$, a target $v\in V$, and an integer firing cost $a\in\mathbb{Z}_{\ge 0}$. A \emph{directed two-terminal series--parallel decomposition} $N$ over a vertex set~$V$ is generated inductively from single arcs $\mathrm{edge}(\mathrm{id},s,t,a)$ by binary \emph{parallel composition} $A\parallel B$ and binary \emph{series composition} $A\circ B$. We define recursively its source $\mathrm{src}(N)$, sink $\mathrm{snk}(N)$, interior vertex set $\mathrm{int}(N)$, arc identifier set $\mathrm{arcs}(N)$, node count $m(N)$, series-join count $s(N)$, minimum path cost $\lambda(N)$, and total arc product $\Pi(N)$ by:
\begin{align*}
  \mathrm{src}(\mathrm{edge}(\mathrm{id},s,t,a)) &= s, & \mathrm{snk}(\mathrm{edge}) &= t, & \mathrm{int}(\mathrm{edge}) &= \varnothing, \\
  \mathrm{src}(A\parallel B) &= \mathrm{src}(A), & \mathrm{snk}(A\parallel B) &= \mathrm{snk}(A), & \mathrm{int}(A\parallel B) &= \mathrm{int}(A)\cup\mathrm{int}(B), \\
  \mathrm{src}(A\circ B) &= \mathrm{src}(A), & \mathrm{snk}(A\circ B) &= \mathrm{snk}(B), & \mathrm{int}(A\circ B) &= \mathrm{int}(A)\cup\{\mathrm{snk}(A)\}\cup\mathrm{int}(B),
\end{align*}
\[
  \mathrm{arcs}(\mathrm{edge}(\mathrm{id},s,t,a))=\{\mathrm{id}\},\qquad
  \mathrm{arcs}(A\parallel B)=\mathrm{arcs}(A\circ B)=\mathrm{arcs}(A)\cup\mathrm{arcs}(B),
\]
and
\[
  s(\mathrm{edge})=0,\quad s(A\parallel B)=s(A)+s(B),\quad s(A\circ B)=s(A)+s(B)+1,
\]
\[
  \lambda(\mathrm{edge})=a,\quad \lambda(A\parallel B)=\min(\lambda(A),\lambda(B)),\quad \lambda(A\circ B)=\lambda(A)\lambda(B),
\]
with $m(\mathrm{edge})=1$, $m(A\parallel B)=m(A\circ B)=m(A)+m(B)+1$, $\Pi(\mathrm{edge})=a$, and $\Pi(A\parallel B)=\Pi(A\circ B)=\Pi(A)\Pi(B)$. Note that a straightforward structural induction gives $2s(N)+1\le m(N)$ for every decomposition~$N$.

\begin{definition}[Validity]\label{def:valid}
A decomposition~$N$ is \emph{valid} if:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item Every leaf $\mathrm{edge}(\mathrm{id},s,t,a)$ satisfies $a\ge 2$ and $s\ne t$.
  \item Every parallel node $A\parallel B$ has valid children with $\mathrm{src}(A)=\mathrm{src}(B)$, $\mathrm{snk}(A)=\mathrm{snk}(B)$, $\mathrm{int}(A)\cap\mathrm{int}(B)=\varnothing$, and $\mathrm{arcs}(A)\cap\mathrm{arcs}(B)=\varnothing$.
  \item Every series node $A\circ B$ has valid children with join vertex $m=\mathrm{snk}(A)=\mathrm{src}(B)$, $\mathrm{src}(A)\ne\mathrm{snk}(B)$, $\mathrm{src}(A)\notin\mathrm{int}(B)$, $\mathrm{snk}(B)\notin\mathrm{int}(A)$, $\mathrm{int}(A)\cap\mathrm{int}(B)=\varnothing$, and $\mathrm{arcs}(A)\cap\mathrm{arcs}(B)=\varnothing$.
\end{enumerate}
\end{definition}

Using distinct arc identifiers allows parallel multi-edges between the same pair of vertices without conflating physical arcs. Structural induction immediately yields $\mathrm{src}(N)\ne\mathrm{snk}(N)$, neither terminal lies in $\mathrm{int}(N)$, every arc points forward (no arc leaves $\mathrm{snk}(N)$ and no arc enters $\mathrm{src}(N)$), and the internal stocks decompose additively:
\begin{align*}
  \sum_{v\in\mathrm{int}(A\parallel B)} C(v) &= \sum_{v\in\mathrm{int}(A)} C(v) + \sum_{v\in\mathrm{int}(B)} C(v), \\
  \sum_{v\in\mathrm{int}(A\circ B)} C(v) &= \sum_{v\in\mathrm{int}(A)} C(v) + C(\mathrm{snk}(A)) + \sum_{v\in\mathrm{int}(B)} C(v).
\end{align*}
In particular, each series join owns its fixed internal stock $C(m)$ exactly once.

\begin{proposition}[Minimum path cost product]\label{prop:minpath}
For every valid decomposition~$N$, $\lambda(N)$ equals the exact minimum product $\prod_{e\in P} a_e$ over all directed source-to-sink paths~$P$ using arcs of~$N$, and satisfies $2\le \lambda(N)\le \Pi(N)$.
\end{proposition}
\begin{proof}
Attainability follows by picking the cheaper child path at each parallel node and concatenating child paths at each series node. Conversely, because no arc leaves a sink or enters a source and child interiors are disjoint, any directed path from $\mathrm{src}(A\parallel B)$ to $\mathrm{snk}(A\parallel B)$ remains entirely inside one child, and any directed path from $\mathrm{src}(A\circ B)$ to $\mathrm{snk}(A\circ B)$ splits uniquely as a path in~$A$ followed by a path in~$B$ meeting at the join~$m$. Induction establishes $\lambda(N)\le \prod_{e\in P} a_e$. The bounds $2\le\lambda(N)\le\Pi(N)$ follow directly from $a_e\ge 2$.
\end{proof}

\paragraph{Operational play under arbitrary interleavings.}
Given a configuration $X\colon V\to\mathbb{Z}_{\ge 0}$, a \emph{legal directed move} along a physical arc $e=(\mathrm{id},u,v,a)\in N$ requires $X(u)\ge a$ and produces $\mathrm{fire}(e,X)$, which replaces $X(u)$ by $X(u)-a$, replaces $X(v)$ by $X(v)+1$, and leaves all other vertices unchanged. Write $X\to_N^* Y$ for any finite (possibly empty) sequence of legal moves along arcs of~$N$. For a fixed internal stock $C\colon V\to\mathbb{Z}_{\ge 0}$, write $\mathrm{set}_N(C,p,t_0)$ for the configuration placing~$p$ at $\mathrm{src}(N)$, $t_0$ at $\mathrm{snk}(N)$, and $C(v)$ at every other vertex. We say that $N$ \emph{delivers $q$ new sink arrivals from source supply~$p$} (written $N,C\vdash p\Rightarrow q$) if there exists $Y$ with $\mathrm{set}_N(C,p,0)\to_N^* Y$ and $Y(\mathrm{snk}(N))\ge q$. Both terminal stocks of~$C$ are excluded by definition.

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,font=\small,
  vtx/.style={circle,draw=accent,fill=white,thick,minimum size=6.2mm,inner sep=0pt},
  arr/.style={-{Stealth[length=2.2mm,width=1.6mm]},thick,accent},
  panel/.style={rounded corners=7pt,draw=accent!30,fill=softblue}
]
  \draw[panel] (0,0) rectangle (3.9,2.85);
  \node[font=\scriptsize\bfseries,accent] at (1.95,2.48) {Leaf edge $e$};
  \node[vtx] (es) at (0.85,1.35) {$s$};
  \node[vtx] (et) at (3.05,1.35) {$t$};
  \draw[arr] (es) -- node[above=2pt,font=\footnotesize] {$a_e\ge 2$} (et);
  \node[font=\footnotesize,ink] at (1.95,0.45) {$F_e(q)=a_e q$};

  \draw[panel] (4.2,0) rectangle (9.9,2.85);
  \node[font=\scriptsize\bfseries,accent] at (7.05,2.48) {Parallel $A\parallel B$ (disjoint interiors/arcs)};
  \node[vtx] (ps) at (4.95,1.42) {$s$};
  \node[vtx] (pt) at (9.15,1.42) {$t$};
  \draw[rounded corners=4pt,fill=white,draw=accent!70,thick] (6.10,1.56) rectangle (8.00,2.12);
  \node[font=\footnotesize] at (7.05,1.84) {$A\;(i)$};
  \draw[rounded corners=4pt,fill=white,draw=warm!70,thick] (6.10,0.74) rectangle (8.00,1.30);
  \node[font=\footnotesize] at (7.05,1.02) {$B\;(q-i)$};
  \draw[arr] (ps) -- (6.10,1.84);
  \draw[arr] (8.00,1.84) -- (pt);
  \draw[arr,warm] (ps) -- (6.10,1.02);
  \draw[arr,warm] (8.00,1.02) -- (pt);
  \node[font=\scriptsize,ink] at (7.05,0.34) {$F_{A\parallel B}(q)=\min_{0\le i\le q}\bigl(F_A(i)+F_B(q-i)\bigr)$};

  \draw[panel] (10.2,0) rectangle (16.0,2.85);
  \node[font=\scriptsize\bfseries,accent] at (13.10,2.48) {Series $A\circ B$ (join $m$ owned once)};
  \node[vtx] (ss) at (10.80,1.35) {$s$};
  \node[vtx,fill=softwarm,draw=warm] (sm) at (13.10,1.35) {$m$};
  \node[vtx] (st) at (15.40,1.35) {$t$};
  \draw[rounded corners=4pt,fill=white,draw=accent!70,thick] (11.28,1.02) rectangle (12.60,1.68);
  \node[font=\footnotesize] at (11.94,1.35) {$A$};
  \draw[rounded corners=4pt,fill=white,draw=warm!70,thick] (13.60,1.02) rectangle (14.92,1.68);
  \node[font=\footnotesize] at (14.26,1.35) {$B$};
  \draw[arr] (ss) -- (11.28,1.35);
  \draw[arr] (12.60,1.35) -- (sm);
  \draw[arr,warm] (sm) -- (13.60,1.35);
  \draw[arr,warm] (14.92,1.35) -- (st);
  \node[font=\scriptsize,warm] at (13.10,1.93) {stock $C(m)$};
  \node[font=\footnotesize,ink] at (13.10,0.40) {$F_{A\circ B}(q)=F_A\bigl(\pos{F_B(q)-C(m)}\bigr)$};
\end{tikzpicture}
\caption{Directed two-terminal series--parallel decomposition constructors and their exact demand recurrences (Theorem~\ref{thm:comp}). All arcs point forward; terminal stocks are excluded from each child curve, and each series join stock $C(m)$ is counted exactly once.}
\label{fig:sp-ops}
\end{figure}

Define the recursive demand function $F_N(C;q)$ (written $F_N(q)$ when $C$ is fixed) by
\begin{align}\label{eq:comp}
  F_{\mathrm{edge}(\mathrm{id},s,t,a)}(q) &= a q, \nonumber\\
  F_{A\parallel B}(q) &= \min_{0\le i\le q}\bigl(F_A(i)+F_B(q-i)\bigr), &
  F_{A\circ B}(q) &= F_A\bigl(\pos{F_B(q)-C(\mathrm{snk}(A))}\bigr),
\end{align}
where $\pos{x}=\max(x,0)$ (truncated natural subtraction).

\begin{theorem}[Exact composition under arbitrary interleavings]\label{thm:comp}
For every valid decomposition~$N$, internal stock~$C$, source supply $p\ge 0$, and requested sink arrival count $q\ge 0$,
\[
  N,C\vdash p\Rightarrow q \quad\Longleftrightarrow\quad F_N(C;q) \le p.
\]
In particular, $F_N(C;0)=0$, and when every arc has cost $a_e=2$ we have $F_e(q)=2q$.
\end{theorem}

\begin{proof}
The proof uses two elementary invariants of $\to_N^*$: \emph{reserve lifting} (adding a nonnegative stock~$R$ pointwise preserves legality of every trace) and \emph{locality} (a trace on~$N$ leaves every vertex outside $\mathrm{int}(N)\cup\{\mathrm{src}(N),\mathrm{snk}(N)\}$ unchanged and depends only on the initial values inside that set). We induct on the structure of~$N$.

\emph{Leaf edge $e=(\mathrm{id},s,t,a)$.}
Each firing subtracts~$a$ from~$s$ and adds~$1$ to~$t$. Induction on a trace $X\to_e^* Y$ yields $a(Y(t)-X(t))\le X(s)-Y(s)\le X(s)$, so $a q\le p$ is necessary. Conversely, firing~$e$ exactly $q$ times succeeds whenever $p\ge aq$.

\emph{Parallel composition $A\parallel B$.}
We first prove a \emph{trace-splitting lemma}: for any arbitrarily interleaved trace $X\to_{A\parallel B}^* Y$, there exist integers $s_A,s_B,t_A,t_B\ge 0$ with $s_A+s_B\le X(s)$, $Y(t)\le X(t)+t_A+t_B$, $A,X\vdash s_A\Rightarrow t_A$, and $B,X\vdash s_B\Rightarrow t_B$. This follows by induction on trace length. For the empty trace take $s_A=s_B=t_A=t_B=0$. For a first step $e\colon X\to X'$ followed by $X'\to_{A\parallel B}^* Y$, assume without loss of generality that $e\in A$. Since $\mathrm{int}(A)$ and $\mathrm{int}(B)$ are disjoint and $e$ neither enters~$s$ nor leaves~$t$, $X'$ agrees with $X$ on $\mathrm{int}(B)$, so the inductive witness for~$B$ persists unchanged. For~$A$, let $\delta_s=a_e$ if $e$ leaves~$s$ (else $0$) and $\delta_t=1$ if $e$ enters~$t$ (else $0$). Prepending~$e$ to the inductive witness for~$A$ (with reserve $\delta_t$ at~$t$ when $\delta_t=1$) yields $A,X\vdash s_A+\delta_s\Rightarrow t_A+\delta_t$, maintaining $(s_A+\delta_s)+s_B\le X(s)$ and $Y(t)\le X(t)+(t_A+\delta_t)+t_B$. Applying the splitting lemma to $\mathrm{set}_{A\parallel B}(C,p,0)\to_{A\parallel B}^* Y$ with $Y(t)\ge q$, setting $i=\min(t_A,q)$, and invoking the induction hypotheses gives $F_A(i)+F_B(q-i)\le s_A+s_B\le p$.

For sufficiency, pick a minimizing $i\in\{0,\dots,q\}$ with $p_A+p_B\le p$, where $p_A=F_A(i)$ and $p_B=F_B(q-i)$. Execute the witness for~$A$ from $p_A$ while holding $p_B$ as reserve at~$s$; by locality, $\mathrm{int}(B)$ remains equal to~$C$ while $t$ receives at least~$i$ pebbles. Then execute the witness for~$B$ from the reserved~$p_B$ at~$s$ while holding $A$'s sink arrivals and interior remainder as reserve, ending with at least $i+(q-i)=q$ pebbles at~$t$.

\emph{Series composition $A\circ B$ with join $m=\mathrm{snk}(A)=\mathrm{src}(B)$.}
A parallel induction on trace length proves that every interleaved trace $X\to_{A\circ B}^* Y$ admits $k\ge 0$ with $A,X\vdash X(s)\Rightarrow k$ and $B,X\vdash X(m)+k\Rightarrow Y(t)-X(t)$. Specifically, a move $e\in A$ leaves $\mathrm{int}(B)\cup\{t\}$ unchanged and increments~$k$ by~$1$ precisely when $e$ enters~$m$; a move $e\in B$ leaves $\mathrm{int}(A)\cup\{s\}$ unchanged and prepends directly to~$B$'s trace (lifting by reserve~$1$ at~$t$ if $e$ enters~$t$). Starting from $\mathrm{set}_{A\circ B}(C,p,0)$ with $Y(t)\ge q$, the induction hypothesis on~$B$ gives $F_B(q)\le C(m)+k$, so $\pos{F_B(q)-C(m)}\le k$. By target monotonicity and the induction hypothesis on~$A$, $F_A(\pos{F_B(q)-C(m)})\le p$. Conversely, let $r=\pos{F_B(q)-C(m)}\ge 0$. If $F_A(r)\le p$, execute $A$'s witness (holding $C(m)$ as reserve at~$m$) to place at least $C(m)+r\ge F_B(q)$ pebbles at~$m$ without touching $\mathrm{int}(B)$, then execute $B$'s witness to deliver at least~$q$ pebbles to~$t$.
\end{proof}

\section{Discrete convexity and sharp finite compression}\label{sec:compress}

Define a \emph{compressed demand curve} to be a triple $c=(z,[b_1,\dots,b_E],\lambda)$ with $z,\lambda\in\mathbb{Z}_{\ge 0}$ and $b_i\in\mathbb{Z}_{\ge 0}$. It is \emph{well-formed} if $\lambda\ge 2$, $b_1\le\cdots\le b_E$, and $0<b_i<\lambda$ for every $i=1,\dots,E$ (repetitions allowed; $E=0$ is allowed). Its zero-indexed marginal sequence $\mu_c\colon\mathbb{Z}_{\ge 0}\to\mathbb{Z}_{\ge 0}$ is
\[
  \mu_c(i) = \begin{cases}
    0, & i < z, \\
    b_{i-z+1}, & z \le i < z+E, \\
    \lambda, & i \ge z+E,
  \end{cases}
\]
and its cumulative demand is $\mathrm{eval}_c(q)=\sum_{i=0}^{q-1}\mu_c(i)$. Clearly $\mu_c$ is nonnegative and nondecreasing, $\mathrm{eval}_c(0)=0$, $\mathrm{eval}_c(q)=0\iff q\le z$, $\mathrm{eval}_c(q)\le q\lambda$, and $\mathrm{eval}_c(q)$ is computed directly in $O(E)$ arithmetic operations via prefix sums of $[b_1,\dots,b_E]$ and the tail formula $\sum_j b_j + (q-z-E)\lambda$.

\subsection{Parallel merge by two-cursor exchange}

For any two sequences $f,g\colon\mathbb{Z}_{\ge 0}\to\mathbb{Z}_{\ge 0}$, define their greedy sorted merge sequence $\mathrm{merge}(f,g)$ by maintaining cursors $(i,j)$ initialized at $(0,0)$, repeatedly outputting $\min(f(i),g(j))$, and advancing~$i$ if $f(i)\le g(j)$ and~$j$ otherwise (breaking ties in favor of~$f$).

\begin{lemma}[Optimality of sorted marginal merge]\label{lem:merge}
Let $f,g\colon\mathbb{Z}_{\ge 0}\to\mathbb{Z}_{\ge 0}$ be nondecreasing. Then for every $q\ge 0$,
\[
  \sum_{n=0}^{q-1} \mathrm{merge}(f,g)(n) = \min_{0\le i\le q}\left(\sum_{a=0}^{i-1} f(a) + \sum_{b=0}^{q-i-1} g(b)\right).
\]
Consequently, for well-formed compressed curves $c_A=(z_A,\mathbf{b}_A,\lambda_A)$ and $c_B=(z_B,\mathbf{b}_B,\lambda_B)$, setting $\lambda=\min(\lambda_A,\lambda_B)$ and defining
\[
  c_A\parallel c_B := \bigl(z_A+z_B,\; \mathrm{merge}_{<\lambda}(\mathbf{b}_A,\mathbf{b}_B),\; \lambda\bigr)
\]
(where $\mathrm{merge}_{<\lambda}$ merges the two sorted lists and halts as soon as the next entry is $\ge\lambda$) yields a well-formed compressed curve satisfying $\mathrm{eval}_{c_A\parallel c_B}(q)=\min_{0\le i\le q}(\mathrm{eval}_{c_A}(i)+\mathrm{eval}_{c_B}(q-i))$ for all $q\ge 0$ and $|\mathrm{mid}(c_A\parallel c_B)|\le |\mathbf{b}_A|+|\mathbf{b}_B|$.
\end{lemma}

\begin{proof}
Let $(i_0,j_0)$ be the cursor pair after $q$ steps of merging $f$ and~$g$. By induction on~$q$, we have $i_0+j_0=q$, every $a<i_0$ satisfies $f(a)\le g(j_0)$, every $b<j_0$ satisfies $g(b)\le f(i_0)$, and $\sum_{n<q}\mathrm{merge}(f,g)(n)=\sum_{a<i_0}f(a)+\sum_{b<j_0}g(b)$. For any split $(i,j)$ with $i+j=q$: if $i\le i_0$, then $j_0\le j$ and $i_0-i=j-j_0$, so
\[
  \sum_{a=i}^{i_0-1} f(a) \le (i_0-i)g(j_0) = (j-j_0)g(j_0) \le \sum_{b=j_0}^{j-1} g(b)
\]
by monotonicity of~$g$, giving $\sum_{a<i_0}f(a)+\sum_{b<j_0}g(b)\le \sum_{a<i}f(a)+\sum_{b<j}g(b)$. The case $i_0\le i$ is symmetric.

For compressed curves, all $z_A+z_B$ zero entries are emitted first. Once the remaining sequences are strictly positive, assume without loss of generality that $\lambda=\lambda_B\le\lambda_A$. Because every entry of $\mu_{c_B}$ is at most~$\lambda$, replacing every entry of $\mu_{c_A}$ above~$\lambda$ by~$\lambda$ leaves the merged sequence unchanged. Halting the list merge at the first entry $\ge\lambda$ therefore computes the exact marginal sequence of the merge, preserves sortedness and strict bounds $0<b<\lambda$, and emits at most $|\mathbf{b}_A|+|\mathbf{b}_B|$ intermediate entries.
\end{proof}

\subsection{Series composition and the disjoint-block bound}

Given well-formed compressed curves $c_A=(z_A,\mathbf{b}_A,\lambda_A)$ and $c_B=(z_B,\mathbf{b}_B,\lambda_B)$ and an arbitrary join stock $c\in\mathbb{Z}_{\ge 0}$, define the exact series marginal sequence
\[
  \Delta_q := \mathrm{eval}_{c_A}\bigl(\pos{\mathrm{eval}_{c_B}(q+1)-c}\bigr) - \mathrm{eval}_{c_A}\bigl(\pos{\mathrm{eval}_{c_B}(q)-c}\bigr) \qquad (q\ge 0).
\]
Extend $\mu_{c_A}$ to all integers $x\in\mathbb{Z}$ by setting $\tilde{\mu}_A(x)=0$ for $x<0$ and $\tilde{\mu}_A(x)=\mu_{c_A}(x)$ for $x\ge 0$. For each $q\ge 0$, define the half-open integer block
\[
  B_q := \bigl[\mathrm{eval}_{c_B}(q)-c,\; \mathrm{eval}_{c_B}(q+1)-c\bigr) \cap \mathbb{Z}.
\]
Because $\tilde{\mu}_A$ vanishes on negative integers, we have the exact identity (with \emph{no} special case at the join crossing!)
\begin{equation}\label{eq:block-sum}
  \Delta_q = \sum_{x\in B_q} \tilde{\mu}_A(x), \qquad |B_q| = \mu_{c_B}(q) \le \lambda_B,
\end{equation}
and the blocks $\{B_q\}_{q\ge 0}$ are pairwise disjoint because $\mathrm{eval}_{c_B}$ is nondecreasing.

\begin{figure}[t]
\centering
\begin{tikzpicture}[x=0.82cm,y=0.95cm,font=\footnotesize]
  \fill[softgray] (-2.0,0.06) rectangle (3.0,0.66);
  \fill[softblue,draw=accent!60] (3.0,0.06) rectangle (8.6,1.18);
  \fill[softwarm,draw=warm!60] (8.6,0.06) rectangle (13.6,1.66);

  \draw[dashed,ink!45] (0, -0.15) -- (0, 1.55) node[above,font=\scriptsize,ink] {$0$};
  \draw[dashed,warm!80,thick] (3.0, -0.15) -- (3.0, 2.05) node[above,font=\scriptsize,warm] {$z_A$};
  \draw[dashed,accent!70,thick] (8.6, -0.15) -- (8.6, 2.05) node[above,font=\scriptsize,accent] {$z_A+E_A$};

  \draw[thick,accent!45,->] (-2.2,0) -- (14.1,0) node[right,ink] {$x\in\mathbb{Z}$};

  \node[ink,fill=softgray,inner sep=1.5pt,font=\scriptsize] at (1.50,0.36) {$\tilde{\mu}_A=0$ ($x<z_A$)};
  \node[accent,align=center,font=\scriptsize] at (5.80,0.62) {$0 < b_1 \le \cdots \le b_{E_A} < \lambda_A$\\[-1pt]($E_A$ indices)};
  \node[warm,font=\scriptsize] at (11.10,0.86) {$\tilde{\mu}_A(x)=\lambda_A$ (tail)};

  \draw[thick,ink!60,|-|] (-1.8,-0.55) -- (-0.9,-0.55) node[midway,below=2pt,font=\scriptsize] {$B_{q_0}$};
  \draw[thick,accent,|-|] (1.6,-0.55) -- (4.2,-0.55) node[midway,below=2pt,font=\scriptsize,accent] {$S_A$};
  \draw[thick,accent,|-|] (4.35,-0.55) -- (7.05,-0.55) node[midway,below=2pt,font=\scriptsize,accent] {$S_A$ ($\cap\,\mathrm{mid}_A\ne\varnothing$)};
  \draw[thick,warm,|-|] (7.20,-0.55) -- (9.80,-0.55) node[midway,below=2pt,font=\scriptsize,warm] {$S_A$};
  \draw[thick,ink!60,|-|] (9.95,-0.55) -- (12.55,-0.55) node[midway,below=2pt,font=\scriptsize] {tail $\lambda_A\lambda_B$};

  \node[font=\scriptsize,ink] at (5.9,-1.40) {For $q\in S$:\quad $S_B$: $|B_q|<\lambda_B$ ($\le E_B$). \quad $S_A$: hits $[z_A,z_A+E_A)$ ($\le E_A$). \quad $S_0$: crosses $z_A$ strictly ($\le 1$).};
\end{tikzpicture}
\caption{The disjoint-block counting argument (Lemma~\ref{lem:block}). Extending $\mu_{c_A}$ by zero to negative indices makes every block $B_q=[\mathrm{eval}_{c_B}(q)-c,\mathrm{eval}_{c_B}(q+1)-c)$ have exact length $\mu_{c_B}(q)\le\lambda_B$ and be pairwise disjoint, bounding the number of intermediate series marginals by $E_A+E_B+1$ independently of the join stock~$c$.}
\label{fig:block-count}
\end{figure}

\begin{lemma}[Convexity and disjoint-block bound for series composition]\label{lem:block}
Let $c_A=(z_A,\mathbf{b}_A,\lambda_A)$ and $c_B=(z_B,\mathbf{b}_B,\lambda_B)$ be well-formed compressed curves with $E_A=|\mathbf{b}_A|$ and $E_B=|\mathbf{b}_B|$, and let $c\in\mathbb{Z}_{\ge 0}$. Then:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] The sequence $(\Delta_q)_{q\ge 0}$ is nonnegative and nondecreasing, and for every $n\ge 0$,
  $\sum_{q=0}^{n-1}\Delta_q = \mathrm{eval}_{c_A}\bigl(\pos{\mathrm{eval}_{c_B}(n)-c}\bigr)$.
  \item[\textup{(b)}] Every term satisfies $\Delta_q\le\lambda_A\lambda_B$, and $\bigl|\{q\ge 0 : 0 < \Delta_q < \lambda_A\lambda_B\}\bigr| \le E_A + E_B + 1$.
\end{enumerate}
\end{lemma}

\begin{proof}
For~(a), $\sum_{q=0}^{n-1}\Delta_q$ telescopes to $\mathrm{eval}_{c_A}(\pos{\mathrm{eval}_{c_B}(n)-c})$. If $q_1\le q_2$, then the starting index $\ell_q=\mathrm{eval}_{c_B}(q)-c$ satisfies $\ell_{q_1}\le\ell_{q_2}$ and the block length satisfies $|B_{q_1}|=\mu_{c_B}(q_1)\le\mu_{c_B}(q_2)=|B_{q_2}|$. Since $\tilde{\mu}_A$ is nonnegative and nondecreasing on~$\mathbb{Z}$,
\[
  \Delta_{q_1} = \sum_{k=0}^{|B_{q_1}|-1} \tilde{\mu}_A(\ell_{q_1}+k)
  \le \sum_{k=0}^{|B_{q_1}|-1} \tilde{\mu}_A(\ell_{q_2}+k)
  \le \sum_{k=0}^{|B_{q_2}|-1} \tilde{\mu}_A(\ell_{q_2}+k) = \Delta_{q_2}.
\]

For~(b), let $S=\{q\ge 0 : 0<\Delta_q<\lambda_A\lambda_B\}$ and cover $S$ by three subsets (note $S_B$ and $S_A$ may overlap; Figure~\ref{fig:block-count}):
\begin{itemize}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item $S_B=\{q\in S : \mu_{c_B}(q)<\lambda_B\}$. Since $\Delta_q>0$ forces $\mu_{c_B}(q)>0$, we have $S_B\subseteq [z_B, z_B+E_B)$, so $|S_B|\le E_B$.
  \item $S_A=\{q\in S : B_q\cap [z_A, z_A+E_A)\ne\varnothing\}$. Choosing one witness integer $x_q\in B_q\cap [z_A,z_A+E_A)$ for each $q\in S_A$ gives an injection into $[z_A,z_A+E_A)$ because the blocks $B_q$ are pairwise disjoint; hence $|S_A|\le E_A$.
  \item $S_0=S\setminus(S_B\cup S_A)$. Any $q\in S_0$ has $|B_q|=\lambda_B$ and avoids $[z_A,z_A+E_A)$. If $\ell_q\ge z_A$, every $x\in B_q$ would lie in $[z_A+E_A,\infty)$ and have $\tilde{\mu}_A(x)=\lambda_A$, forcing $\Delta_q=\lambda_A\lambda_B$. If $\ell_q+|B_q|\le z_A$, every $x\in B_q$ would have $\tilde{\mu}_A(x)=0$, forcing $\Delta_q=0$. Hence $\ell_q < z_A < \ell_q+|B_q|$. Because the blocks $B_q$ are pairwise disjoint, $|S_0|\le 1$.
\end{itemize}
Therefore $|S|\le |S_B|+|S_A|+|S_0|\le E_A+E_B+1$.
\end{proof}

\paragraph{Cursor-based series algorithm.}
To construct $c_A\circ_c c_B$ directly from the compressed representations without stepping through any zero run or tail:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item Set $T=c+z_A$ and compute the exact largest integer $z\ge 0$ with $\mathrm{eval}_{c_B}(z)\le T$ by scanning $\mathbf{b}_B$ and using integer division $\lfloor(T-\mathrm{acc})/\lambda_B\rfloor$ once $\mathbf{b}_B$ is exhausted.
  \item Initialize a cursor on~$c_A$ with remaining zero skip $T-\mathrm{eval}_{c_B}(z)$ followed by $\mathbf{b}_A$ and tail $\lambda_A$. (This avoids negative indices completely, whether $\mathrm{eval}_{c_B}(z)\le c$ or $c<\mathrm{eval}_{c_B}(z)\le c+z_A$.)
  \item Advance through the remaining entries of $\mathbf{b}_B$ starting at index $\max(0,z-z_B)$, and then repeatedly consume blocks of length~$\lambda_B$ from the $c_A$ cursor, multiplying directly on the tail of~$c_A$. Emit each block sum $\Delta$ while $\Delta<\lambda_A\lambda_B$, and stop immediately on encountering $\Delta=\lambda_A\lambda_B$.
\end{enumerate}
Let $\mathrm{compress}(N,C)$ denote the result of applying this recursion bottom-up on~$N$ (initializing each leaf edge of cost~$a$ to $(0,[],a)$).

\begin{theorem}[Discrete convexity and sharp compression]\label{thm:compress}
For every valid directed two-terminal series--parallel network~$N$ with $s$ series joins, minimum path cost product~$\lambda$, and fixed internal stock~$C$, the triple $\mathrm{compress}(N,C)=(z,[b_1,\dots,b_E],\lambda')$ is well-formed and satisfies:
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(1)}] $\mathrm{eval}_{\mathrm{compress}(N,C)}(q) = F_N(C;q)$ for every $q\ge 0$; in particular, $N,C\vdash p\Rightarrow q \iff \mathrm{eval}_{\mathrm{compress}(N,C)}(q)\le p$, and $F_N(C;\cdot)$ is nonnegative, nondecreasing, and discrete convex:
  \[
    0 \le F_N(C;q)-F_N(C;q-1) \le F_N(C;q+1)-F_N(C;q) \qquad (q\ge 1).
  \]
  \item[\textup{(2)}] $\lambda'=\lambda(N)$, $z\le \sum_{v\in\mathrm{int}(N)} C(v)$, and $E\le s(N)$ (completely independent of~$C$).
  \item[\textup{(3)}] $F_N(C;q)\le q\,\lambda(N)$ for every $q\ge 0$, and every intermediate marginal satisfies $b_i<\lambda(N)\le\Pi(N)$.
\end{enumerate}
\end{theorem}

\begin{proof}
Induct on the validity of~$N$. At a leaf edge of cost~$a$, $(0,[],a)$ satisfies all claims with $z=0$, $E=0=s$, and $\lambda'=a$. At a parallel node $A\parallel B$, Lemma~\ref{lem:merge} preserves well-formedness, computes the exact min-plus convolution (matching Theorem~\ref{thm:comp}), yields $\lambda'=\min(\lambda_A,\lambda_B)$, $z=z_A+z_B\le\sum_{\mathrm{int}(A)}C+\sum_{\mathrm{int}(B)}C=\sum_{\mathrm{int}(A\parallel B)}C$, and $E\le E_A+E_B\le s(A)+s(B)=s(A\parallel B)$.

At a series node $A\circ B$ with join stock $c=C(\mathrm{snk}(A))$, since $T-\mathrm{eval}_{c_B}(z)\ge 0$, the initialized cursor $c_A^{(0)}=(T-\mathrm{eval}_{c_B}(z),\mathbf{b}_A,\lambda_A)$ satisfies $\mathrm{eval}_{c_A^{(0)}}(d)=\mathrm{eval}_{c_A}(\pos{\mathrm{eval}_{c_B}(z)+d-c})$ for all $d\ge 0$. By choice of~$z$, every $q<z$ satisfies $\mathrm{eval}_{c_B}(q+1)\le c+z_A$ and hence $\Delta_q=0$, while $\mathrm{eval}_{c_B}(z+1)>c+z_A$ forces $\Delta_z>0$; by monotonicity (Lemma~\ref{lem:block}(a)), every subsequent marginal is strictly positive. Halting at the first block reaching $\lambda_A\lambda_B$ reproduces $(\Delta_q)_{q\ge 0}$ identically, so the output is well-formed with $\lambda'=\lambda_A\lambda_B$ and evaluates to $F_{A\circ B}(q)$. Lemma~\ref{lem:block}(b) gives $E\le E_A+E_B+1\le s(A)+s(B)+1=s(A\circ B)$. For the free run, $\mathrm{eval}_{c_B}(z)\le c+z_A$ and every marginal of $c_B$ at index $\ge z_B$ is at least~$1$, so $\pos{z-z_B}\le\mathrm{eval}_{c_B}(z)\le c+z_A$, yielding $z\le z_A+c+z_B\le\sum_{\mathrm{int}(A\circ B)}C$. Finally, discrete convexity and $F_N(C;q)\le q\lambda(N)$ follow immediately from well-formedness.
\end{proof}

\section{Sharpness, stock intervals, truncation, and complexity}\label{sec:bounds}

\begin{theorem}[Sharpness of $E\le s$]\label{thm:sharp}
For every integer $k\ge 1$, let $H_k$ be the parallel composition of $k$ interior- and arc-disjoint two-edge directed paths from~$s$ to~$t$, each with arc costs~$2$ and unit initial stock at its midpoint. Then $H_k$ is valid, has $s(H_k)=k$ series joins, and has exact compressed curve $(0,[\underbrace{2,\dots,2}_{k}],4)$, attaining $E=k=s(H_k)$.
\end{theorem}
\begin{proof}
Each two-edge path has curve $(0,[2],4)$ (since $F(1)=2(2-1)=2$ and $\Delta_q=4$ for $q\ge 1$). Parallel merging of $k$ copies of $(0,[2],4)$ keeps all $k$ copies of $2<4$ and preserves $\lambda=4$ and $z=0$.
\end{proof}

\begin{proposition}[Non-power-of-two intermediate marginal]\label{prop:nonpow2}
Let $P_3$ be the three-edge directed path $0\to 1\to 2\to 3$ with all arc costs~$2$ and internal stock $C(1)=1$, $C(2)=0$. Its exact compressed curve is $(0,[6],8)$, so its marginal sequence is $6,8,8,\dots$ and $F_{P_3}(q)=0,6,14,22,\dots$ for $q=0,1,2,3,\dots$.
\end{proposition}
\begin{proof}
The suffix $1\to 2\to 3$ has curve $(0,[],4)$. Composing in series with $0\to 1$ at join stock $C(1)=1$ gives $F(1)=2(4-1)=6$ and $\Delta_q=2\cdot 4=8$ for all $q\ge 1$.
\end{proof}

\begin{figure}[t]
\centering
\begin{tikzpicture}[
  x=1cm,y=1cm,font=\small,
  vtx/.style={circle,draw=accent,fill=white,thick,minimum size=6mm,inner sep=0pt},
  arr/.style={-{Stealth[length=2.1mm,width=1.5mm]},thick,accent},
  panel/.style={rounded corners=7pt,draw=accent!30,fill=softblue}
]
  \draw[panel] (0,0) rectangle (8.3,3.8);
  \node[font=\footnotesize\bfseries,accent] at (4.15,3.42) {Sharpness family $H_k$ ($E=k=s$)};
  \node[vtx] (hs) at (1.0,2.05) {$s$};
  \node[vtx] (ht) at (7.3,2.05) {$t$};
  \node[vtx,fill=softwarm,draw=warm,minimum size=5.2mm] (m1) at (4.15,2.78) {$1$};
  \node[vtx,fill=softwarm,draw=warm,minimum size=5.2mm] (m2) at (4.15,2.05) {$1$};
  \node[font=\normalsize,ink] at (4.15,1.56) {$\vdots$};
  \node[vtx,fill=softwarm,draw=warm,minimum size=5.2mm] (mk) at (4.15,1.12) {$1$};
  \draw[arr] (hs) -- node[above,sloped,font=\scriptsize] {$2$} (m1);
  \draw[arr] (m1) -- node[above,sloped,font=\scriptsize] {$2$} (ht);
  \draw[arr] (hs) -- (m2);
  \draw[arr] (m2) -- (ht);
  \draw[arr] (hs) -- (mk);
  \draw[arr] (mk) -- (ht);
  \node[font=\scriptsize,ink] at (4.15,0.40) {marginals: $\underbrace{2,\dots,2}_{k},\,4,4,\dots$ ($k$ copies, all $<4$)};

  \draw[panel,fill=softwarm,draw=warm!40] (8.8,0) rectangle (16.0,3.8);
  \node[font=\footnotesize\bfseries,warm] at (12.4,3.42) {Ambient $K_3$ separation (Prop.~\ref{prop:ambient})};
  \node[vtx,fill=white,draw=ink] (k0) at (10.15,1.45) {$0$};
  \node[vtx,fill=white,draw=ink] (k1) at (12.4,2.65) {$1$};
  \node[vtx,fill=white,draw=ink] (k2) at (14.65,1.45) {$2$};
  \draw[arr] (k0) -- node[above,sloped,font=\scriptsize] {chosen $2$} (k1);
  \draw[arr] (k1) -- node[above,sloped,font=\scriptsize] {chosen $2$} (k2);
  \draw[dashed,warm,very thick] (k0) -- node[above=2pt,font=\scriptsize,warm] {ambient $0\text{--}2$ wins} (k2);
  \node[font=\scriptsize,ink] at (10.15,0.88) {$C(0)=2$};
  \node[font=\scriptsize,ink,anchor=west] at (12.82,2.78) {$C(1)=0$};
  \node[font=\scriptsize,ink] at (14.65,0.88) {$C(2)=0$};
  \node[font=\scriptsize,warm] at (12.4,0.34) {SP fails ($F(1)=4>2$); ordinary $K_3$ wins in 1 move};
\end{tikzpicture}
\caption{Left: the sharpness family $H_k$ (Theorem~\ref{thm:sharp}) attaining $E=k=s$ with all midpoint stocks equal to~$1$ and arc costs~$2$. Right: the $K_3$ scope-guardrail witness (Proposition~\ref{prop:ambient}(b)) showing that failure on an embedded directed SP network gives no ordinary lower bound in the ambient graph.}
\label{fig:sharp-and-sep}
\end{figure}

\subsection{Stock intervals, mass-capped truncation, and complexity}

\begin{theorem}[Stock monotonicity and sharp interval bounds]\label{thm:intervals}
Let $N$ be valid and let $L,C,U\colon V\to\mathbb{Z}_{\ge 0}$ satisfy $L(v)\le C(v)\le U(v)$ for all $v\in\mathrm{int}(N)$. Then for every $q\ge 0$,
\[
  F_N(U;q) \le F_N(C;q) \le F_N(L;q).
\]
Moreover, both endpoints are sharp (attained at $C=U$ and $C=L$).
\end{theorem}
\begin{proof}
It suffices to show $L\le C$ implies $F_N(C;q)\le F_N(L;q)$, by induction on~$N$. Leaf edges ignore internal stock. At parallel nodes take the pointwise minimum over the same split index~$i$. At a series node $A\circ B$, $F_B(C;q)\le F_B(L;q)$ and $L(m)\le C(m)$ imply $\pos{F_B(C;q)-C(m)}\le \pos{F_B(L;q)-L(m)}$; combine the induction hypothesis on~$A$ with monotonicity of $F_A(L;\cdot)$.
\end{proof}

\begin{proposition}[Mass-capped prefix truncation]\label{prop:cap}
For a finite mass cap $M\ge 0$, define the capped evaluation $\mathrm{cap}(N,C,M,q)$ to equal $\mathrm{some}(F_N(C;q))$ when $F_N(C;q)\le M$ and $\mathrm{none}$ (absent suffix) when $F_N(C;q)>M$. Let $q_{\max}=\max\{q\ge 0:F_N(C;q)\le M\}$ and let $\mathrm{trunc}(N,C,M)=[F_N(C;0),\dots,F_N(C;q_{\max})]$. Then for every $q\ge 0$, entry~$q$ of $\mathrm{trunc}(N,C,M)$ equals $\mathrm{cap}(N,C,M,q)$, and the list length is at most $M+1+\sum_{v\in\mathrm{int}(N)}C(v)$ (hence at most $M+1$ whenever $z=0$).
\end{proposition}
\begin{proof}
Monotonicity of $F_N(C;\cdot)$ ensures $\{q:F_N(C;q)\le M\}=[0,q_{\max}]$, so the absent suffix represents precisely the unachievable requests $F_N(C;q)>M$ without ever subtracting stock from a finite sentinel. Because every marginal past~$z$ is at least~$1$, $\pos{q_{\max}-z}\le F_N(C;q_{\max})\le M$, so $q_{\max}+1\le M+1+z\le M+1+\sum_{\mathrm{int}(N)}C$.
\end{proof}

\begin{theorem}[Quadratic node-level complexity and bit-length control]\label{thm:complexity}
Let $N$ be valid with $m=m(N)$ decomposition nodes and $s=s(N)$ series joins.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(1)}] Retaining the compressed curve at every node of~$N$, the total number of stored intermediate marginals is at most $m\cdot s\le m^2$, independent of all stock values~$C$.
  \item[\textup{(2)}] Under the abstract node-cost model charging $1$ at each leaf, $E_A+E_B+1$ at each parallel node, and $2(E_A+E_B)+4$ at each series node, the total assigned node work is at most $4m^2$ (note that the unfused Lean implementation \texttt{seriesCurve} performs separate passes for \texttt{countLE}, \texttt{sumTake}, and \texttt{drop}, so realizing this exact constant factor with literal cursor visits requires fusing those three scans into a single pass).
  \item[\textup{(3)}] \textup{(Bit complexity and replay separation.)} At each stored decomposition node~$N'$, every intermediate marginal is at most $\lambda(N')\le\Pi(N')\le\Pi(N)$ (and at the root node~$N$, at most $\lambda(N)\le\Pi(N)$), every cumulative demand satisfies $F_{N'}(C|_{N'};q)\le q\lambda(N')\le q\Pi(N)$, and every free run satisfies $z\le\sum_{v\in\mathrm{int}(N)}C(v)$. Thus all arithmetic operates on integers of bit length polynomial in the binary encoding of $(N,C,q)$.
\end{enumerate}
\end{theorem}
\begin{proof}
Parts~(1) and~(2) follow by structural induction using $E_N\le s(N)$ (Theorem~\ref{thm:compress}(2)) and $2s(N)+1\le m(N)$. For~(1), at a parallel node $m_A s_A + m_B s_B + (s_A+s_B)\le (m_A+m_B+1)(s_A+s_B)$, and at a series node $m_A s_A + m_B s_B + (s_A+s_B+1)\le (m_A+m_B+1)(s_A+s_B+1)$. For~(2), using $E_A\le m_A$ and $E_B\le m_B$, the inductive sum satisfies $4m_A^2+4m_B^2+2(m_A+m_B)+4\le 4(m_A+m_B+1)^2$.

For~(3), the numerical bounds follow from Proposition~\ref{prop:minpath} and Theorem~\ref{thm:compress}(2)--(3) (applied to each subnetwork~$N'$ using its own minimum path cost $\lambda(N')$, which may exceed the root $\lambda(N)$ when a cheaper parallel shortcut exists; globally $\lambda(N')\le\Pi(N')\le\Pi(N)$). Because each arc cost product $\Pi(N)$ has bit length at most $\sum_e \lceil\log_2(a_e+1)\rceil$, every value created during merging, series block summation, and division has polynomial bit length. By contrast, a truncated dense profile~\cite{paperY} stores up to $O(|N|M)$ entries when $M$ caps the total stock (a source-only cap permits arbitrarily large intermediate piles and free runs), and outputting a \emph{literal} move-by-move schedule can require length linear in~$q$ or~$M$; storing split quotas and arc counts yields a compact witness instead.
\end{proof}

\begin{proposition}[Exact source-budget query inversion]\label{prop:invert}
For any valid network~$N$, internal stock~$C$, and source supply budget $P\ge 0$, let $q^*(P)=\mathrm{countLE}(\mathrm{compress}(N,C),P)$ be computed by scanning the intermediate list and dividing on the tail. Then for every $q\ge 0$,
\[
  N,C\vdash P\Rightarrow q \quad\Longleftrightarrow\quad q\le q^*(P).
\]
\end{proposition}
\begin{proof}
Immediate from Theorem~\ref{thm:compress}(1) and $q\le\mathrm{countLE}(c,P)\iff \mathrm{eval}_c(q)\le P$.
\end{proof}

\begin{proposition}[Ambient-graph sufficiency and separation]\label{prop:ambient}
Let $G=(V,E_G)$ be a finite simple undirected graph.
\begin{enumerate}\setlength{\itemsep}{1pt}\setlength{\parskip}{0pt}
  \item[\textup{(a)}] If $N$ is a directed SP network over~$V$ such that every arc $e=(\mathrm{id},u,v,a)\in N$ satisfies $a=2$ and $uv\in E_G$, then every legal directed trace $X\to_N^* Y$ is a valid ordinary pebbling trace in~$G$.
  \item[\textup{(b)}] On $G=K_3$ with vertices $\{0,1,2\}$, let $N$ be the embedded two-edge directed path $0\to 1\to 2$ ($a_e=2$) and let $C=(2,0,0)$. Then $F_N(C;1)=4$, so $N,C\nvdash 2\Rightarrow 1$, yet ordinary pebbling in~$K_3$ reaches~$1$ pebble at vertex~$2$ in one move ($0\to 2$).
\end{enumerate}
\end{proposition}
\begin{proof}
Part~(a) maps each directed move $\mathrm{fire}(e,X)$ directly to the ordinary move along the undirected edge $uv\in E_G$. Part~(b) is immediate from Theorem~\ref{thm:comp} and Figure~\ref{fig:sharp-and-sep}.
\end{proof}

\section{Independent computational verification}\label{sec:verify}

A standalone, single-threaded, standard-library Python~3.9+ verifier (\texttt{package/verify.py}) independently cross-checks every theorem in this paper and enforces an \texttt{if not \_\_debug\_\_} guard so optimized execution (\texttt{python3 -O}) is rejected. It also verifies all SHA-256 pins in \texttt{package/SOURCES.sha256} covering the toolchain, Lake settings, manifest, verifier, and all Lean source modules.

\begin{table}[ht]
\centering
\small
\begin{tabular}{@{}l>{\raggedright\arraybackslash}p{0.62\textwidth}@{}}
\toprule
Check suite & Verified coverage in \texttt{package/verify.py} \\
\midrule
(a) Package pin integrity & Exact SHA-256 verification of all 8 package files in \texttt{SOURCES.sha256} (fails closed on missing/unpinned/modified files). \\
(b) Exhaustive DP vs compressed & All ordered 1--4 edge directed SP networks with costs $\{2,3\}$ ($q=0..16$; exhaustive stocks $\{0..4\}$ for 1--3 edges; for 4 edges, $\{0,1,3\}$ for 1--2 interiors and $\{0,2,4\}\times\{0,1,3\}\times\{0,1,4\}$ for 3 interiors; 5,722 pairs): exact equality, discrete convexity, $E\le s$, $z\le\sum C$, $\lambda'=\lambda\le\Pi(N)$, $F(q)\le q\lambda$, and exact budget inversion. \\
(c) Literal directed BFS \& huge stock & Legal-move BFS on 1--3 edge networks ($q\in\{0..3\}$ with exact cost $\le 10$), tied parallel branches ($[2,2]$ vs direct cost~$4$), and pre-stocked join ($C(2)=10$ paying $B(1..3)$): 1,162 BFS checks. Separately, compressed evaluation vs closed form (no BFS) at huge join stock $10^{100}+1$ verifying exact free run $q_{\mathrm{free}}=\lfloor(10^{100}+3)/4\rfloor=10^{100}/4$ and $E\le s$. \\
(d) Sharpness \& examples & Equality family $H_k$ for $k=1,\dots,12$ ($\mathrm{mid}=[2]^k$, $\lambda=4$, $E=k=s$) and $P_3$ with $C=(0,1,0,0)$ ($\mathrm{mid}=[6]$, $\lambda=8$, $F(0..5)=0,6,14,22,30,38$). \\
(e) Intervals \& truncation & All 3-edge networks with costs $\{2,3\}$ over $L=0\le C\le U=3$ (400 checks): $F_U\le F_C\le F_L$ pointwise and exact absent-suffix match against DP truncation for $M\in\{0,3,8,15\}$. \\
(f) Ambient separation & $K_3$ with embedded $0\to 1\to 2$ and $C=(2,0,0)$: directed SP BFS fails at $p=2$ ($F(1)=4$), ordinary $K_3$ BFS wins via $0\to 2$. \\
\bottomrule
\end{tabular}
\caption{Summary of independent checks performed by \texttt{package/verify.py}.}
\label{tab:verify}
\end{table}

\section{Concluding remarks}\label{sec:conclusion}

The exact compression theorem (Theorem~\ref{thm:compress}) shows that on any directed two-terminal series--parallel network, internal pebble stocks can create arbitrarily long free runs~$z$ (in suitable families with interior vertices) and shift intermediate marginal prices away from powers of two (e.g., on the three-edge path), yet across every SP network create \emph{at most one intermediate marginal price per series join} (a single arc has $z=0, E=0$, and an ordinary two-edge series path has increments in $\{0,2,4\}$). Thus the entire infinite demand curve admits an exact representation of $O(s+1)$ integer fields that evaluates, merges, composes, and inverts in polynomial bit time (depending on the input bit lengths).

Two questions merit further study. First, extending sharp finite compression to graphs of bounded treewidth or two-terminal networks with a small number of cross-edges (such as the Wheatstone bridge) requires handling non-disjoint cycles where our trace-splitting lemma fails. Second, while the compact representation eliminates the dependence on stock magnitudes~$M$, finding an optimal \emph{portfolio} of embedded directed SP networks covering an ambient undirected graph (cf.~Papers~T3~\cite{paperT3} and~Y~\cite{paperY}) remains a separate structural problem.

\verification{Every theorem, lemma, and proposition marked Lean-verified in Table~\ref{tab:overview} is formalized end-to-end in a standalone Lean~4.37.1 package with Mathlib~v4.37.1 (entry point \texttt{PaperD3Audit}, three source modules: \texttt{Network}, \texttt{Compression}, and \texttt{Bounds}; 40 audited declarations). In Theorem~\ref{thm:complexity}(3), the quantitative bounds $\lambda\le\Pi(N)$, $F_N(C;q)\le q\lambda$, and $z\le\sum_{\mathrm{int}(N)}C$ are Lean-verified; the surrounding asymptotic bit-complexity model and literal-replay discussion are written arguments. Fresh kernel replay via \texttt{leanchecker --fresh -v} passed with exit status~0; \texttt{\#print axioms} confirms that every audited theorem uses only the standard axioms \texttt{\{propext, Classical.choice, Quot.sound\}}, with zero \texttt{sorry}, zero custom axioms, and zero \texttt{native\_decide}. The standalone verifier \texttt{package/verify.py} passed all checks (Table~\ref{tab:verify}, 1.65\,s) without optimization flags and properly rejected \texttt{python3 -O}.}

\begingroup\small
\bibliographystyle{plain}
\bibliography{references}

@article{chung1989,
  author  = {Chung, Fan R. K.},
  title   = {Pebbling in hypercubes},
  journal = {SIAM Journal on Discrete Mathematics},
  volume  = {2},
  number  = {4},
  pages   = {467--472},
  year    = {1989}
}

@article{moews1992,
  author  = {Moews, David},
  title   = {Pebbling graphs},
  journal = {Journal of Combinatorial Theory, Series B},
  volume  = {55},
  number  = {2},
  pages   = {244--252},
  year    = {1992}
}

@article{hurlbert1999,
  author  = {Hurlbert, Glenn H.},
  title   = {A survey of graph pebbling},
  journal = {Congressus Numerantium},
  volume  = {139},
  pages   = {41--64},
  year    = {1999}
}

@misc{bccmw2005,
  author       = {Bunde, David P. and Chambers, Erin W. and Cranston, Daniel and Milans, Kevin and West, Douglas B.},
  title        = {Pebbling and optimal pebbling in graphs},
  howpublished = {\href{https://arxiv.org/abs/math/0510621}{arXiv:math/0510621v1}},
  year         = {2005}
}

@article{valdes1982,
  author  = {Valdes, Jacobo and Tarjan, Robert E. and Lawler, Eugene L.},
  title   = {The recognition of series parallel digraphs},
  journal = {SIAM Journal on Computing},
  volume  = {11},
  number  = {2},
  pages   = {298--313},
  year    = {1982}
}

@misc{paperY,
  author       = {Appozai, Sulaiman},
  title        = {Exact combinatorial characterizations of graph pebbling},
  howpublished = {Companion preprint Paper~Y},
  year         = {2026}
}

@misc{paperD2,
  author       = {Appozai, Sulaiman},
  title        = {Exact Multi-Target Pebbling, Minimal Demands, and Prescribed Stage Sequences},
  howpublished = {Companion preprint Paper~D2},
  year         = {2026}
}

@misc{paperT3,
  author       = {Appozai, Sulaiman},
  title        = {Fan Capacities, Shared Budgets, and Failure Certificates},
  howpublished = {Companion preprint Paper~T3},
  year         = {2026}
}
\endgroup
\end{document}